\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,enumitem,microtype}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,breaklinks=true,colorlinks=true]{hyperref}
\definecolor{deep}{HTML}{173F50}
\definecolor{accent}{HTML}{00676D}
\hypersetup{linkcolor=deep,urlcolor=accent,citecolor=accent,pdfauthor={Zhonghan Wang},pdfsubject={Equilibrium covariances and nonequilibrium fluctuations on the integer line}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\papertitle}[2]{%
\hypersetup{pdftitle={#1}}%
\thispagestyle{plain}\noindent{\sffamily\small\bfseries\color{accent} TRANSPORT AND EQUILIBRIUM\hfill PREPRINT}\par
\vspace{5pt}\hrule\vspace{14pt}
\noindent{\LARGE\bfseries\color{deep}\raggedright #2\par}
\vspace{12pt}\noindent{\large Zhonghan Wang}\hfill{\small 3 January 2027}\par
\vspace{4pt}}

\newcommand{\T}{\mathbb T}

\newcommand{\prob}{\mathbb P}
\newcommand{\cV}{\mathcal V}

\newcommand{\cF}{\mathcal F}
\newcommand{\cW}{\mathcal W}
\newcommand{\perm}{\mathrm{perm}}
\newcommand{\mix}{\mathrm{mix}}

\newcommand{\ex}{\operatorname{Exp}}
\newcommand{\Dkl}{D_{\mathrm{KL}}}

\newcommand{\eps}{\varepsilon}
\numberwithin{equation}{section}

\begin{document}
\papertitle{Two deterministic heat conductors with identical equilibrium covariances and different nonequilibrium fluctuations}{Two deterministic heat conductors with identical equilibrium covariances and different nonequilibrium fluctuations}

\begin{abstract}
We construct two invertible deterministic systems on the integer line.
At every positive temperature they have the same equilibrium means and
covariances of site energy and bond current at all space--time separations.
The joint law of two consecutive currents on one bond distinguishes
the systems. Both systems obey the heat equation with diffusivity $1/3$ and
have the same Gaussian equilibrium density fluctuations. From a smooth
nonconstant temperature profile, however, every nonzero smooth compactly
supported density test has strictly larger limiting variance at positive
times in the system that permutes the ports. We express the gap as a
weighted integral of the variance of initial temperature under the heat
kernel. Up to a fixed number of port histories, the permutations have
the same effect as independent uniform draws. In the other system,
ordering observations by moving toral controls yields a martingale.
We identify its conditional variance by proving space--time local
equilibrium through a stationary measure argument. All randomness
is in the initial condition.
\end{abstract}

\section{What equilibrium covariances determine}

A detector records the total energy of each cell and the signed energy
crossing each bond in one time step. Suppose we know the mean of every
reading and the covariance of every pair, for every constant temperature.
Can we predict even the variance of a macroscopic density fluctuation
during relaxation from a temperature gradient? We give two systems for
which the answers differ. The same linear evolution propagates the mean
and the same equilibrium covariance enters the current sum. The
difference comes from the distribution of energy among incoming ports
during relaxation.

Each site has $q=3b$ complex ports, $b\ge1$ fixed, with $b$ ports of each
velocity $-1,0,1$. We write $x_i^n$ for the energy entering site $i$ at
step $n$, and $d_i^n$ for the net transfer to the right across $(i,i+1)$
during that step. A local Gibbs preparation gives the initial ports
independent circular complex Gaussian laws of variances $T_0(i/N)$.
The additional variables at time zero are independent of the ports and
have the product laws specified in Section~\ref{sec:maps}. Every
probability statement averages over this initial preparation, including
the controls. The dynamics and the number of variables per site are
independent of $N$.

Let $P$ be the transition operator with weights $1/3$ on $-1,0,1$, and
write $H_t=\exp(t\partial_X^2/3)$ on $\R$, with kernel $p_t$ for $t>0$.
Assume $T_0$ is smooth, bounded above and bounded away from zero, and
constant outside a compact interval. Put $T_t=H_tT_0$,
$k_t=\lfloor N^2t\rfloor$, and
\[
 m_i^n=q(P^n T_0(\cdot/N))_i,\qquad
 j_i^n=(m_i^n-m_{i+1}^n)/3 .
\]
For real $\phi,\psi\in C_c^\infty(\R)$ use $\phi_i=\phi(i/N)$ and set
\begin{align}
 Y_t^N(\phi)&=N^{-1/2}\sum_i\phi_i(x_i^{k_t}-m_i^{k_t}),\label{eq:Y}\\
 J_t^N(\psi)&=N^{-3/2}\sum_{n<k_t}\sum_i\psi_i(d_i^n-j_i^n).
 \label{eq:J}
\end{align}
Time sums start at zero. We use $\ex(u)$ for the exponential law of mean $u$.

\begin{theorem}\label{th:main}
For the permutation and mixing systems of Section~\ref{sec:maps}, the
following conclusions hold on $\Z$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=4pt]
\item At $T_0=T>0$, all means and pairwise covariances of $x,d$ agree,
including the mixed covariances. In particular, for $n\ge0$,
\begin{equation}\label{eq:eq}
 \Cov_T(x_i^n,x_j^0)=qT^2(P^n)_{ij},\qquad
 \sum_i\E_T[d_i^n d_0^0]=2bT^2\one_{\{n=0\}} .
\end{equation}
The equilibrium law of $(d_0^0,d_0^1)$ differs between the systems
as quantified in Proposition~\ref{prop:atom}.
\item In both systems $\E x_i^n=m_i^n$ and $\E d_i^n=j_i^n$.
For fixed $t$, the empirical energy $N^{-1}\sum_i\phi_i x_i^{k_t}$
and the integrated current $N^{-2}\sum_{n<k_t,i}\psi_i d_i^n$
converge in $L^2$ to
\[
 q\int_{\R}\phi T_t\dd X,\qquad
 -b\int_0^t\int_{\R}\psi\,\partial_X T_s\dd X\dd s ,
\]
respectively. At constant $T$ the two density fields have the same
centered Gaussian limit in finite-dimensional distributions, with
covariance $qT^2\int_{\R}\phi(X)(H_{|t-u|}\psi)(X)\dd X$ at times $t,u$.
\item At $t>0$, $i/N\to X$, the energy of any one incoming port in
the permutation system converges in law to
\begin{equation}\label{eq:expmixture}
 \int_{\R}p_t(X-Z)\,\ex(T_0(Z))\dd Z ,
 \qquad\text{with second moment }2H_t(T_0^2)(X).
\end{equation}
The mixing system has local product Gibbs law at temperature $T_s(X)$
in space--time averages, including quadratic energy tests, as specified
in Proposition~\ref{prop:replace}.
\item The mixing density field converges in finite-dimensional
distributions to
\begin{equation}\label{eq:gauss}
 Y_t(\phi)=\sqrt q\,\cW_0(T_0 H_t\phi)
 +\sqrt{2b}\int_0^t\int_{\R} T_s(X)\partial_X H_{t-s}\phi(X)\,
                      W(\dd s,\dd X),
\end{equation}
where $\cW_0,W$ are independent standard spatial and space--time white
noises. Its second moments converge. The variance difference is
\begin{align}
 &\lim_{N\to\infty}
 \big[\Var_{\perm}Y_t^N(\phi)-\Var_{\mix}Y_t^N(\phi)\big]\notag\\
 &\qquad=4b\int_0^t\int_{\R}
 \big[H_s(T_0^2)-(H_sT_0)^2\big]\,
             |\partial_X H_{t-s}\phi|^2\dd X\dd s .\label{eq:gap}
\end{align}
It is strictly positive for every nonconstant $T_0$, $t>0$ and
$\phi\ne0$. Every subsequential law of the corresponding permutation
reading then differs from the law in \eqref{eq:gauss}.
\end{enumerate}
\end{theorem}

Here and below the last assertion concerns a scalar reading. We leave
the full nonequilibrium fluctuation law of the permutation system open.
The space--time averaging in (iii) is essential to the proof on the
mixing side. We make no assertion there about thermalization at an
individually prescribed microscopic site and time.

\subsection*{Relation to stochastic transport models}
In the random interchange process, transpositions on edges move labels
without changing the marks they carry. See Caputo, Liggett and
Richthammer \cite{CLR} for the process on a graph and Rahman and
Vir\'ag \cite{RV} for a Brownian trajectory limit on paths.
The permutation mechanism here also preserves every individual energy.
It uses synchronous site permutations followed by directed shifts.
The independent-permutation representation in
Section~\ref{sec:hist} holds for up to a prescribed number of histories.
Two suffice for the variance, and four will control the tails.

In the Kipnis--Marchioro--Presutti (KMP) model \cite{KMP}, a bond
clock triggers a split of the pooled energy $E$ into $UE$ and
$(1-U)E$ with $U$ uniform on $[0,1]$. Bertini, Gabrielli and Lebowitz
\cite{BGL} study fluctuations of the boundary-driven stationary state.
Our comparison concerns relaxation on the whole line. The mixing device
uses deterministic Hamiltonian gates and phase interference within each
cell. Its local Gibbs law requires a proof because the same control
appears at many different times. We use spatial entropy and local
averaging in the spirit of hydrodynamic limits \cite{KL}, deriving the
invariance under individual gates directly from the deterministic map.
Throughout, \emph{mixing} describes how the site map combines the ports.
We impose no dynamical mixing hypothesis.

\subsection*{How the proof works}
The current has a discrete gradient part and a centered remainder.
For both systems the second moment of this remainder can be computed
by averaging over a single site operation. The averaging is justified
differently in the two systems. The permutation calculation follows
a few ports backwards. The mixing calculation groups together all uses
of the same control and uses exact Fourier cancellation.
Section~\ref{sec:mom} turns the resulting estimates into moment bounds.
Sections~\ref{sec:stationary} and~\ref{sec:thermal} determine which
local state enters the mixing calculation. Finally, the backward heat
weights of Section~\ref{sec:weights} turn both calculations into
variances of the same density test.

\section{The two maps}\label{sec:maps}

\subsection{Ports and transport}
At a site let $z_a=(Q_a+\mathrm i P_a)/\sqrt2$, $1\le a\le q$,
with canonical form $\sum_a dQ_a\wedge dP_a$. Write $I_a=|z_a|^2$,
$x=\sum_a I_a$. Fix velocities $v_a$ of the stated multiplicities.
First apply a site map preserving $x$. Denote its outgoing energies by
$O_{i,a}^n$ and their sums over velocities $+1,-1,0$ by $R_i^n,L_i^n,S_i^n$.
Then move the entire outgoing complex coordinate $a$ to port $a$ at
$i+v_a$. Thus
\begin{equation}\label{eq:conservation}
 d_i^n=R_i^n-L_{i+1}^n,\qquad
 x_i^{n+1}=R_{i-1}^n+S_i^n+L_{i+1}^n,\qquad
 x_i^{n+1}-x_i^n=d_{i-1}^n-d_i^n .
\end{equation}
A circular Gaussian of variance $T$ has density
$(\pi T)^{-1}\exp(-|z|^2/T)$ relative to planar area.
Write $\Gamma_T$ for the product of this law over all ports and sites.

\subsection{Permutation system}
Fix $r\ge4$ and distinct integers $c_j>1$ for $1\le j\le r$.
At a site store $r$ elements of the symmetric group $\mathfrak S_q$.
Use their ordered product to permute the ports, and shift column $j$
of the stored elements to the right by $c_j$ sites. Initially the
elements $A_{j,i}$ are independent and uniform. The permutation at
$(n,i)$ therefore equals
\begin{equation}\label{eq:permutation}
 \sigma(n,i)=A_{1,i-c_1n}\cdots A_{r,i-c_rn}.
\end{equation}
This formula unwinds the autonomous update. Every sum of the same
function of individual port energies is preserved under the resulting
rearrangement, whenever the sum is defined.

\subsection{Mixing system}
Each site carries a separate control $X_\alpha\in\T^2$,
$\T=\R/\Z$, for each of the following $2q-1$ Hamiltonians, in the
order displayed and in increasing index within each list.
\begin{equation}\label{eq:gates}
 A_a=1-e^{-I_a}\quad (1\le a\le q),\qquad
 A_{a,q}=e^{-I_a-I_q}\operatorname{Re}(\overline z_a z_q)
                         \quad(1\le a<q).
\end{equation}
Here $A$ denotes a Hamiltonian only in the mixing system.
For each gate run its Hamiltonian flow $\Phi_\alpha$ for time
$f(X_\alpha)=\cos(2\pi X_{\alpha,1})$. Call the composition $K$,
and write $z'=Kz$, $I'_a=|z'_a|^2$. The vector fields and their first
derivatives are bounded because the derivatives in the active
coordinates are polynomials times decaying Gaussians. Invariance under a common phase
rotation implies conservation of the sum of the active actions.

Use another $q$ controls $X_{*,a}\in\T^2$ at the same site to produce
the outgoing vector
\begin{equation}\label{eq:DFT}
 U\operatorname{diag}\big(e^{2\pi\mathrm i X_{*,a,1}}\big)z',
 \qquad U_{ja}=q^{-1/2}\exp(2\pi\mathrm i ja/q).
\end{equation}
All controls start independently with Haar law. After every use, apply
the same automorphism to each control and move it $c$ sites right,
where $c\ge3$ is an integer. The automorphism and its eigendata are
\begin{equation}\label{eq:M}
 M=\begin{pmatrix}m&1\\m^2-1&m\end{pmatrix},\quad
 \lambda=m+\sqrt{m^2-1},\quad e_\pm=(1,\pm\sqrt{m^2-1})^{\mathsf T},
 \quad Me_\pm=\lambda^{\pm1}e_\pm .
\end{equation}
Write $\omega$ for the entire control configuration and
$\mathcal B\omega$ for its update. Let $F$ be the map on $(\omega,z)$.
Both $F$ and $F^{-1}$ are continuous in the product topology and have
finite propagation. With controls fixed the dependence of ports
travels at most one site per step.

Choose $L>1$ bounding the Lipschitz constants in the port variables
of each full or partial step and its inverse, using the supremum of
the absolute coordinate differences. Such a bound follows by multiplying
the flow bounds $\exp(\sup\|D X_{A_\alpha}\|)$ and the Fourier matrix
bound $\sqrt q$ in this norm. It is independent of $m$.
Fix an integer $m$ so large that $\lambda>\max(100,L)$.
For unbounded configurations a supremum estimate below is always on
the difference produced by a specified perturbation.

\subsection{Invariant preparation and mechanical realization}
For every fixed control configuration, each local map preserves
Lebesgue volume and $x$. It therefore preserves the Gaussian product
at common temperature, and streaming preserves the full product as
well. Conditional on all initial controls, the law at every one time
is still $\Gamma_T$ in equilibrium. The joint product of the controls
and $\Gamma_T$ is invariant. In the mixing case denote it by
$\pi_T=\pi_\omega\otimes\Gamma_T$. These are single-time statements.

For clarity, the controls can be given canonical partners
$Y_\alpha\in\T^2$ with form $\sum_j dX_{\alpha,j}\wedge dY_{\alpha,j}$.
The Hamiltonian $f(X_\alpha)A_\alpha$ implements the corresponding
gate and subtracts $\nabla f(X_\alpha)A_\alpha$ from $Y_\alpha$.
The phase gate is the unit-time map of $-2\pi X_{*,a,1} I_a$ in a
local lift. It adds $2\pi I'_a$ to $Y_{*,a,1}$, and the map is
independent of the lift. Update partners by $M^{-\mathsf T}$ and
shift them with the controls. They have no feedback. The other
operations are unitary transformations or permutations of canonical
pairs. The discrete labels of the permutation map specify equal-volume
components and carry zero energy. Unused variables may be appended to
either system.

On a finite periodic chain the full step $F_{\rm full}$ thus gives
a symplectic gluing map. Adjoin a common coordinate $u$ of period one
and its conjugate $J>0$, with form $du\wedge dJ$, and glue the section
at $u=1$ to $u=0$ by $F_{\rm full}$. In local charts the Hamiltonian
$J+\sum_i x_i$ agrees on overlaps. The flow advances $u$ at speed one
and produces a common phase rotation between crossings. This rotation
commutes with the gates and has no effect on the energy readings.
Equivalently one can cancel it in the gluing map. The line calculation
uses only the section map. Any fixed macroscopic observation window up
to time $SN^2$ has the same input cone in a periodic realization whose
length divided by $N^2$ tends to infinity, with the initial data matched
on that cone. No assertion about repeated windings on an $N$-site ring
is needed.

\section{A bounded family of permutation histories}\label{sec:hist}

The auxiliary system in this section uses independent uniform
permutations at all space--time sites and the same initial port law.
It serves to calculate particular distributions of the deterministic
permutation system.

\begin{lemma}\label{lem:peel}
If a finite set $D$ of space--time sites lies on the union of at most
$r$ paths with displacement at most one per step, its permutations
in \eqref{eq:permutation} are independent and uniform. The joint law
of the observed histories of at most $r$ specified ports, traced
forward or backward for finite times, agrees with the auxiliary law.
\end{lemma}
\begin{proof}
Consider any nonempty subset $D'$ of $D$. For real $u>1$, $i-un$
decreases strictly along each path in increasing time. Its minimum
on $D'$ can therefore occur only at the last point of $D'$ on one
of the paths. After repetitions are removed there are at most $r$
candidate affine functions of $u$. Distinct parallel lines cannot tie,
and at each multiple minimum the slope of the lower envelope drops
strictly. At most $r-1$ abscissae are ties. For some $u=c_j$ the
minimum is unique. At that point the factor in column $j$ occurs
nowhere else in $D'$. Even with every other factor specified, the
product there is uniform by left and right invariance of counting
measure. Removing the point and iterating gives the first assertion.

For an adaptive query, fix a complete candidate transcript including
the permutations at the distinct queried sites. Its consistency with
the prescribed starting slots and the streaming rule is deterministic.
For a consistent transcript its probability is exactly the probability
of that fixed list of permutations. Repeated visits impose the same
constraint only once. Summation over transcripts gives the result.
\end{proof}

In particular any product using at most $r$ incoming port readings
has the same expectation in the two permutation descriptions, with
arbitrary powers on these readings. Outgoing energies are incoming
readings one step later. Sums can be expanded before applying the
lemma. For a square of side $l$, the whole permutation array uses
only $O(l)$ initial group elements for fixed speeds, whereas an
independent array has entropy $l^2\log(q!)$. Thus the restriction on
queries has real content.

We record the scalar martingale argument used twice below. This version
of the martingale central limit argument \cite{Brown} also allows an
initial observable.

\begin{lemma}\label{lem:clt}
In each finite row let $G_j$ be real martingale differences with
respect to $\cF_j$, and let $V_j=\E[G_j^2\mid\cF_{j-1}]$. Suppose
$\sum_j V_j\to v$ in probability for a deterministic $v\ge0$ and
$\sum_j\E|G_j|^{2+\delta}\to0$ for some $0<\delta\le1$.
For any complex $\cF_0$-measurable $B$ with $|B|\le1$, possibly
depending on the row,
\[
 \E[B\exp(\mathrm i\textstyle\sum_jG_j)]-e^{-v/2}\E B\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Discard the first increment that would take the cumulative predictable
variance above $v+1$, and all subsequent increments. This decision is
predictable, and the probability of any change tends to zero. For
the stopped array the modulus of
$Z_k=\exp(\sum_{j\le k}(\mathrm i G_j+V_j/2))$ is bounded by
$e^{(v+1)/2}$. Taylor's formula for the conditional characteristic
function has remainder bounded by
$C\E[|G_j|^{2+\delta}\mid\cF_{j-1}]$. Multiplication by $e^{V_j/2}$
leaves the additional error $C_v V_j^2$, bounded by
$C'_v V_j^{1+\delta/2}$ and hence by conditional Jensen by a constant
times the same conditional moment. Telescoping $\E[B(Z_k-Z_{k-1})]$
gives $\E[BZ_{\rm last}]=\E B+o(1)$. The stopped variance still
converges to $v$ and is bounded, so its exponential can be replaced
in $L^1$ by the constant. Undoing the stopping proves the assertion.
\end{proof}

\begin{lemma}\label{lem:two}
Trace two distinct slots from a common time, in the same direction.
If the starting sites divided by $N$ converge and $l/N^2\to s$,
their endpoint displacements divided by $N$ converge jointly to
independent centered normals of variance $2s/3$. This includes
coincident starting sites. The same statement holds for any fixed
number of distinct slots up to $r$.
\end{lemma}
\begin{proof}
Work in the auxiliary system. In reverse time the first displacement
is determined by the destination slot. After streaming backwards,
the inverse permutation selects an input whose velocity determines
the next displacement, with reversed sign. Use the filtration just
before these selections. Forward selections use the same sampling
rule. At distinct sites selections are independent. At a common site
the slots are sampled without replacement, since the map on slots is
bijective. Each velocity has conditional mean zero and variance $2/3$.
Two velocities at the same site have covariance $-2/[3(q-1)]$.

After omitting the possible initial deterministic displacement let
$Z_h$ be the difference of the two positions. It is a martingale with
increments bounded by two. At $Z_h=0$ the conditional expectation of
$|Z_{h+1}|$ is $a_q=8q/[9(q-1)]$ by counting ordered slot pairs.
Elsewhere convexity gives nonnegative drift of $|Z|$. The predictable variation of $Z$ up to step $l$ is at most $4l$.
Summing the drift bound gives
\begin{equation}\label{eq:visits}
 a_q\E\sum_{h<l}\one_{\{Z_h=0\}}
 \le \E|Z_l|-|Z_0|\le \E|Z_l-Z_0|\le2\sqrt l .
\end{equation}
For any fixed linear combination of the scaled displacements, each
off-diagonal contribution to the predictable variance is bounded in
$L^1$ by $C\sqrt l/N^2$ by \eqref{eq:visits}. The diagonal terms give $2s/3$ times the squared coefficient
norm. The sum of the third absolute moments is $O(l/N^3)$.
Lemma~\ref{lem:clt} and the linear combination criterion prove the
claim, including $s=0$. The visit bound is uniform in the two starting
sites. Lemma~\ref{lem:peel} transfers the result.
\end{proof}

\subsection{Consequences for incoming energies}
Let $I_{i,a}^n$ denote an incoming energy. Conditional on the
permutations, distinct slots at a common time have distinct ancestors
and therefore independent initial energies, each with the temperature
of its own origin. The one-slot limit follows by integrating the
exponential law against the single backward displacement. For
$n/N^2\to s$, $i/N\to X$, uniformly over the finitely many slots, we get
\begin{align}
 \E_{\perm}(I_{i,a}^n)^2&\longrightarrow 2H_s(T_0^2)(X),\notag\\
 \E_{\perm} I_{i,a}^n I_{i,d}^n&\longrightarrow T_s(X)^2
                                    \qquad(a\ne d).\label{eq:inputs}
\end{align}
Indeed the second line uses two independent limiting displacements.
All fixed powers are uniformly integrable by the upper temperature
bound. For $s=0$ both scaled displacements vanish. These sequential
limits are uniform on compact macroscopic windows by subsequence
extraction. They prove \eqref{eq:expmixture}. The same two-history
calculation with arbitrary starting sites gives convergence in $L^2$
of spatial empirical averages of a bounded continuous function or
fixed polynomial of one slot to the corresponding heat mixture.
In the variance of such an average, off-diagonal covariances tend uniformly to zero on compact windows,
and diagonal terms have weight $O(1/N)$. Time averaging follows by
the triangle inequality in $L^2$.

\section{Exact second moments and a test of joint laws}

For a real function $h$ on the three velocities put
$\bar h=\frac13\sum_v h(v)$ and
$\cV(h)=\frac13\sum_v(h(v)-\bar h)^2$. Define
\[
 \eta_i^n(h)=\sum_a h(v_a)O_{i,a}^n-\bar h x_i^n .
\]
Write $h_\pm(v)=\one_{\{v=\pm1\}}$, $\iota(v)=v$.
For any finitely supported array $g$, streaming gives the two identities
\begin{align}
 \sum_i g_i x_i^{n+1}
 &=\sum_i(Pg)_i x_i^n+\sum_i\eta_i^n(v\mapsto g_{i+v}),
                                                        \label{eq:step}\\
 d_i^n&=(x_i^n-x_{i+1}^n)/3+
                 \eta_i^n(h_+)-\eta_{i+1}^n(h_-).       \label{eq:current}
\end{align}

\subsection{One-event variance}
In the auxiliary permutation system, conditional on the inputs, a
uniform permutation gives mean zero for $\eta$ and variance
\begin{equation}\label{eq:wp}
 W^{\perm}(h)=\frac q{q-1}\cV(h)\sum_a(I_a-\bar I)^2,
 \qquad \bar I=x/q .
\end{equation}
Indeed the variance of a draw is the empirical variance, and two
different draws have covariance equal to its negative divided by $q-1$,
since the total is fixed. Distinct events are orthogonal by exposing
the permutations in time order, with any ordering inside a time slice.
One may include all initial port values at the start of this filtration.
For finite sums only a finite input cone is required.

For mixing, keeping $z'$ fixed, integrate the $q$ phases in
\eqref{eq:DFT} with independent uniform laws for this calculation.
Write $\widehat h(k)=q^{-1}\sum_j h(v_j)e^{-2\pi\mathrm i jk/q}$.
With $\theta_a=2\pi X_{*,a,1}$ the centered expression is
\[
 \eta(h)=\sum_{a\ne d}\widehat h(a-d)\overline z'_a z'_d
                         e^{\mathrm i(\theta_d-\theta_a)} .
\]
Only reversed pairs survive squaring and integrating. The mean is
zero and the variance is
\begin{equation}\label{eq:wm}
 W^{\mix}(h)=\sum_{a\ne d}I'_a I'_d|\widehat h(a-d)|^2
       \le \eps_q x^2\cV(h),\qquad \eps_q=1-1/q<1 .
\end{equation}
Indeed $\sum_{k\ne0}|\widehat h(k)|^2=\cV(h)$ by Parseval, and
$\sum_{a\ne d}I'_a I'_d=x^2-\sum_a(I'_a)^2\le(1-1/q)x^2$.
This elementary bound suffices for fixed $q$ and every ordering of the
velocities. No uniformity as $q\to\infty$ will be used. Under $\Gamma_T$
the actions after $K$ are independent exponentials of mean $T$ for
any fixed controls of $K$. Thus
\begin{equation}\label{eq:eqw}
 \E_T W^{\perm}(h)=\E_T W^{\mix}(h)=q T^2\cV(h).
\end{equation}
For the first equality with the right side use
$\E\sum_a(I_a-\bar I)^2=(q-1)T^2$.
For the other use the $q$ ordered pairs at each nonzero difference.

\subsection{Ordering by a moving label}\label{sec:labels}
The following calculation explains exactly when the phase integral
is legitimate in the deterministic system. Reveal the initial ports
and all controls of $K$. A star label $\ell$ consists of the $q$
initial star controls at $\ell$. Expose these labels in decreasing
order. For a finite set of events, first reveal all labels above its
largest label and include intermediate labels as necessary. A site
$(n,i)$ uses label $\ell=i-cn$. At a strictly earlier step $u<n$
every site in its port dependence cone has label at least
\[
 i-(n-u)-cu=\ell+(c-1)(n-u)>\ell .
\]
Consequently all the $z'$ on this label line are known before the
label is exposed. Write $\E_{>\ell}$ for the corresponding conditional
expectation. For any finite deterministic array of real weights set
\[
 G_\ell=\sum_{i-cn=\ell}\eta_i^n(h_{n,i}),\qquad
 V_\ell=\sum_{i-cn=\ell} W_i^{\mix,n}(h_{n,i}).
\]
We claim
\begin{equation}\label{eq:md}
 \E_{>\ell}G_\ell=0,\qquad
 \E_{>\ell}G_\ell^2=V_\ell .
\end{equation}
More generally all conditional moments through degree four agree with
those computed using separate independent phases at every time on
this label. To see this, expand a monomial of degree at most four.
For each port $a$ the frequency at time $n$ is an integer $k_{n,a}$
of magnitude at most four. Pullback to the initial torus gives
$\sum_n k_{n,a}(M^n)^{\mathsf T}(1,0)^{\mathsf T}$.
If some coefficient for $a$ is nonzero and $u$ is its last such
time, the scalar product with $e_+$ has absolute value at least
$\lambda^u(1-4/(\lambda-1))>0$. Haar integration therefore keeps
exactly the terms balanced separately at each time and port.
This proves the claim. Independence of the full phase sequence
would be a much stronger assertion.

\subsection{Equilibrium comparison}
It follows from \eqref{eq:md} and polarization that different events
are orthogonal, including different times on one label. The noises
are orthogonal to the initial field. The same two statements in the
auxiliary permutation model transfer to the actual permutation model
by Lemma~\ref{lem:peel}, since each $\eta$ is linear in incoming
energies on two successive layers. These arguments give zero mean
for arbitrary temperature profiles and yield the stated $m,j$ by
\eqref{eq:step}--\eqref{eq:current}. At equilibrium \eqref{eq:eqw}
determines every covariance within one event by polarization. Iterating
the linear identities expresses any finite list of $x,d$ as a linear
combination of initial energies and noises. Their means and covariance
matrices consequently agree, and the first equality of \eqref{eq:eq}
follows from the initial site variance $qT^2$.

For the second equality, sum the covariance with $d_0^0$ in
\eqref{eq:current} over $i$. Only finitely many terms contribute
for each fixed $n$ by finite propagation and the product preparation.
The gradient telescopes and the remaining sum uses
$\eta_i^n(h_+-h_-)=\eta_i^n(\iota)$. For $n>0$ orthogonality gives
zero. At $n=0$ the two contributions by translation and polarization
give $\E_T W(\iota)=2bT^2$. Stationarity gives the same spatial sum
at negative lags. With the spatial sum taken first the two-sided
Green--Kubo sum divided by $2T^2$ is $b$, in agreement with the
heat capacity $q$ and diffusivity $1/3$.

\begin{proposition}\label{prop:atom}
At equilibrium the probabilities of $d_0^1=-d_0^0$ are
$\binom{q}{b}^{-2}$ for permutation and zero for mixing. For
$x_0^2=x_0^0$ they are $\binom{q}{b}^{-3}$ and zero, respectively.
\end{proposition}
\begin{proof}
For the current, the group arriving from the right at site $0$ must
be sent back to the right, and the group arriving from the left at
site $1$ sent back to the left. These assignments have the displayed
probability by independence of the two site permutations at step 1.
For the energy, the three groups leaving site $0$ must all return,
giving three such assignments. Conditional on all labels the energies
after the first step are independent continuous variables. Any failure
of the required group matching leaves a nontrivial linear equation in
these variables, which holds with probability zero.

For mixing, in the current event leave unrevealed only the star label
used at $(1,0)$, and in the energy event only that at $(1,-1)$ (time
first). Its initial site is $-c$ or $-1-c$, respectively, outside the
step-zero dependence region of the readings in question. The other
step-one sites use different labels. The remaining equation fixes a
level of a single velocity-group output. Its phase variance in
\eqref{eq:wm} is positive almost surely because the indicator has a nonzero
Fourier coefficient away from zero, and all incoming amplitudes after
$K$ are almost surely nonzero. A nonconstant trigonometric polynomial
has level sets of Haar measure zero, by the one-variable polynomial
root bound and induction using Fubini. The unrevealed phases are Haar,
which proves the two zero probabilities.
\end{proof}

\begin{remark}[A mixed pair]
Even the joint law of $(x_0^0,d_0^1)$ distinguishes the systems
when $q=3$. For any $\delta>0$ consider
$\prob(|d_0^1|\le\delta\mid x_0^0\le\delta)$.
In the permutation system, with probability $1/9$, site $0$ sends
its retained slot to the right and site $1$ sends its arrival from
$0$ to the left. Both contributions then came from the original
site $0$, so the conditional probability is at least $1/9$.

In the mixing system this conditional probability tends to zero.
As $\delta$ decreases, the conditioned input at $0$ converges to
zero, independently of the unchanged remaining inputs and controls.
By continuity in the finite input cone the current converges in law
to that from this modified input. At step one site $0$ then receives
two independent complex Gaussian ports from its neighbors and a zero
port from itself, conditional on the step-zero controls. At fixed
controls of $K$, the preimage of any single complex coordinate axis
under this diffeomorphism has real dimension two. Its intersection
with the four-real-dimensional input plane has zero measure on that
plane. Hence almost surely at least two amplitudes after $K$ are
nonzero. For a single output port all off-diagonal Fourier factors
in \eqref{eq:wm} are nonzero. The fresh label at $(1,0)$ therefore
gives a limiting current with no atom at zero by the preceding
argument. Applying weak convergence first to fixed closed intervals
about zero and then shrinking them proves the assertion.
\end{remark}

\section{Moment bounds and the macroscopic mean}\label{sec:mom}

We need uniform integrability of quadratic energy functions in a
nonequilibrium time window. An entropy bound alone controls only the
first energy moment. The next estimates use the strict inequality in
\eqref{eq:wm}.

\begin{lemma}\label{lem:bounds}
For some $2<p\le3$ in the mixing system, and for $p=4$ in the
permutation system, the following bounds hold with constants independent
of time, site and $N$.
\begin{align}
 \sup_{i,n}\|x_i^n\|_p&\le C,\label{eq:xbound}\\
 \left\|\sum_{n,i}\eta_i^n(h_{n,i})\right\|_p
 &\le C\left(\sum_{n,i}\cV(h_{n,i})\right)^{1/2},\label{eq:noisebound}\\
 \left\|\sum_i g_i(x_i^k-m_i^k)\right\|_p&\le C\|g\|_{\ell^2}.
                                                       \label{eq:densitybound}
\end{align}
The weights are deterministic and finitely supported.
\end{lemma}
\begin{proof}
For a partial martingale sum $A$ and its next difference $G$,
\begin{equation}\label{eq:smooth}
 \|A+G\|_p^2\le\|A\|_p^2+(p-1)\|G\|_p^2,\qquad p\ge2 .
\end{equation}
Indeed the first derivative of $\|A+tG\|_p^2$ at zero vanishes by
conditioning. The second derivative, writing $B=A+tG$, is at most
$2(p-1)\|B\|_p^{2-p}\E(|B|^{p-2}G^2)\le2(p-1)\|G\|_p^2$,
since the term from differentiating the outer power with exponent
$2/p$ twice is nonpositive. At a zero of the norm the squared norm
is a quadratic in $t$.

In the mixing system put
$D_\ell^2=\sum_{i-cn=\ell}(x_i^n)^2\cV(h_{n,i})$, known before
revealing $\ell$. By \eqref{eq:md} the conditional $L^2$ norm of
$G_\ell$ is at most $\sqrt{\eps_q}D_\ell$.
Each centered summand satisfies
$|\eta(h)|\le\sqrt{3\cV(h)}\,x$ by nonnegativity.
In the independent phase calculation the fourth moment is a sum
of individual fourth moments and six times the sum of pairwise
products of second moments over unordered pairs. Thus it is at most
$9D_\ell^4$, using \eqref{eq:wm} for the pairs. The frequency argument
of Section~\ref{sec:labels} transfers this bound exactly.
With $1/p=(1-\theta)/2+\theta/4$, conditional interpolation gives
\[
 \big(\E_{>\ell}|G_\ell|^p\big)^{1/p}
 \le C_p D_\ell,\qquad
 C_p=\eps_q^{(1-\theta)/2} 3^{\theta/2}.
\]
Fix $p\in(2,3]$ sufficiently close to $2$ that
$\alpha=(p-1)C_p^2<1$. Applying \eqref{eq:smooth} and the triangle
inequality in $L^{p/2}$ yields
\begin{equation}\label{eq:contraction}
 \left\|\sum_{n,i}\eta_i^n(h_{n,i})\right\|_p^2
 \le\alpha\sum_{n,i}\|x_i^n\|_p^2\cV(h_{n,i}) .
\end{equation}

Write $h_i[g](v)=g_{i+v}$. The exact summation identity
\begin{equation}\label{eq:telescope}
 \sum_{l=0}^{k-1}\sum_i\cV(h_i[P^l g])
 =\sum_{l=0}^{k-1}(\|P^lg\|_{\ell^2}^2-\|P^{l+1}g\|_{\ell^2}^2)
 \le\|g\|_{\ell^2}^2
\end{equation}
follows by summing the average of the three squares and subtracting
the square of the average. Iteration of \eqref{eq:step} gives
\begin{equation}\label{eq:back}
 \sum_i g_i x_i^k=\sum_i(P^kg)_i x_i^0+
 \sum_{n<k,i}\eta_i^n\big(h_i[P^{k-1-n}g]\big).
\end{equation}
Take $g=\one_{\{j\}}$. The first term has $L^p$ norm at most
$M_0=\sup_i\|x_i^0\|_p$. For $M_k=\sup_{i,n\le k}\|x_i^n\|_p$,
finite at fixed $k$ by the input cone and conservation, we obtain
$M_k\le M_0+\sqrt\alpha M_k$ using \eqref{eq:contraction}
and \eqref{eq:telescope}. This proves \eqref{eq:xbound} and then
\eqref{eq:noisebound}. In the centered version of \eqref{eq:back}
the initial term has norm at most $C\|P^kg\|_{\ell^2}$ by independence
and \eqref{eq:smooth}. The same telescoping yields \eqref{eq:densitybound}.

In the auxiliary permutation model every input slot is a transported
initial variable with uniformly bounded fourth moment. The bound
$|\eta(h)|\le\sqrt{3\cV(h)}\,x$ and \eqref{eq:smooth} in time and
site order prove \eqref{eq:noisebound} with $p=4$. The same argument
with \eqref{eq:back} gives \eqref{eq:densitybound}. Expand fourth
powers of the finite sums. Every monomial uses at most four incoming
readings, so Lemma~\ref{lem:peel} transfers the bounds. No time
filtration of independent permutations is assumed for the physical map.
\end{proof}

\subsection{Passage of the means to the heat equation}
For smooth $f$ with bounded derivatives through order four, uniformly
in $0\le l\le SN^2$,
\begin{equation}\label{eq:approx}
 \sup_i |(P^lf(\cdot/N))_i-(H_{l/N^2}f)(i/N)|\le C_{f,S}N^{-2}.
\end{equation}
The one-step Taylor error is bounded by $C N^{-4}\|f^{(4)}\|_\infty$
since both evolutions have second-order term $f''/(3N^2)$.
Iterate by contraction. Normalized forward differences commute with
$P$ and are averages of derivatives on intervals of length $1/N$.
This gives convergence also for the first normalized difference, with
error $O(N^{-1})$ relative to the derivative at the left endpoint.
In particular $Nj_i^n=-b\,\partial_X T_{n/N^2}(i/N)+O(N^{-1})$.

By \eqref{eq:densitybound} the centered variable \eqref{eq:Y} is
bounded in $L^2$. In \eqref{eq:J} the gradient in \eqref{eq:current}
has, per step before normalization, norm at most
$C\|\psi_i-\psi_{i-1}\|_{\ell^2}\le C_\psi N^{-1/2}$ after centering.
The noise uses the weight $\psi_i h_+-\psi_{i-1}h_-$, so by
\eqref{eq:noisebound} its unnormalized sum has norm $O(N^{3/2})$.
Both centered variables therefore have bounded second moments.
Dividing them by $\sqrt N$ and using the Riemann sums of the means
gives the two laws of large numbers in Theorem~\ref{th:main}.

\section{Stationary laws of the mixing map}\label{sec:stationary}

We next prove the microscopic statement needed to evaluate
\eqref{eq:wm} during relaxation. The key step is to isolate one use
of one moving control, despite its infinitely many past and future
uses. All measures in this section concern the closed variables
$(\omega,z)$, with the passive conjugate partners omitted.

Write $\tau$ for the right shift, $(\tau a)_i=a_{i-1}$.
Fix a reference temperature $T_*>0$ and put $\pi=\pi_{T_*}$.
For a translation-invariant probability $\mu$ define
\begin{equation}\label{eq:spec}
 h(\mu)=\lim_{l\to\infty}\frac1l
 \Dkl(\mu_{[1,l]}\Vert\pi_{[1,l]})
 =\sup_{l\ge1}\frac1l\Dkl(\mu_{[1,l]}\Vert\pi_{[1,l]}).
\end{equation}
Relative entropy is $\int g\log g\dd\pi$ for density $g$, and infinity
in the absence of absolute continuity. The chain rule and convexity
give superadditivity on disjoint blocks for a product reference,
which gives \eqref{eq:spec}. Lower semicontinuity follows from the
finite-block variational formula
$D(\rho\Vert\nu)=\sup_f(\int f\dd\rho-\log\int e^f\dd\nu)$ over
bounded continuous $f$. A translation-equivariant map preserving
the reference and having propagation radius $a$ cannot increase $h$.
Indeed, by data processing, the output block entropy is bounded by
the input entropy on $l+2a$ sites. An inverse with the same properties gives
equality. These facts also apply with independent site marks appended.

\begin{proposition}\label{prop:class}
If $\mu$ is invariant under $F$ and $\tau$, has $h(\mu)<\infty$ and
control marginal $\pi_\omega$, then for a probability $\nu$ on
$(0,\infty)$,
\[
                 \mu=\int\pi_T\,\nu(\dd T).
\]
\end{proposition}

\subsection{Translations obtained by conjugation}
Fix one of the $K$ controls in \eqref{eq:gates}. Let $T_\pm(a)$
translate this control at site $i$ by $a_i e_\pm$ and leave all other
coordinates unchanged. For bounded real sequences $a$ form
\begin{align}
 S_k(a)&=F^{-k} T_-(\lambda^{-k}\tau^{ck}a)F^k,\notag\\
 U_k(a)&=F^k T_+(\lambda^{-k}\tau^{-ck}a)F^{-k}.
                                                    \label{eq:hol}
\end{align}
Here $U_k$ denotes a conjugated translation, distinct from the Fourier
matrix $U$. By \eqref{eq:M} the control part is exactly $T_-(a)$ or $T_+(a)$ at
every depth. On ports the difference between depths $k+1$ and $k$ is
bounded in supremum norm by
\[
                   C(L/\lambda)^k\|a\|_\infty .
\]
Indeed compare the two operations first at the end of the common
$k$ steps. A one-step conjugation there changes only the time of
the selected gate by at most $C\lambda^{-k}\|a\|_\infty$, since $f$
has bounded derivative. The field of that gate is bounded on the
whole port space, and the other partial operations have bounded
Lipschitz constants at fixed controls. The compared configurations
then have identical controls and passing them through the remaining
$k$ steps costs at most $L^k$. The same reasoning works in the
opposite direction. This is why we translate only controls of $K$.

Consequently the limits $S(a),U_\infty(a)$ exist and are jointly
continuous in the configuration and $a$ in the product topology on
each bounded parameter box. Each coordinate is a uniform limit of
continuous finite-coordinate functions. The additive group laws
pass to the limit, by joint continuity and the uniform approximation,
as do
\begin{equation}\label{eq:conjugate}
 FS(a)F^{-1}=S(\lambda^{-1}\tau^c a),\qquad
 F^{-1}U_\infty(a)F=U_\infty(\lambda^{-1}\tau^{-c}a).
\end{equation}

\begin{lemma}\label{lem:invhol}
Under the assumptions of Proposition~\ref{prop:class}, $\mu$ is
invariant under both limit transformations for every bounded $a$.
\end{lemma}
\begin{proof}
Put independent uniform marks $a_i$ on $[-1,1]$, with product law
$\gamma$, independent of the input. For a real $t$ let $\rho_t$ be
the law of $(S(ta)(\omega,z),a)$, and $\mu_t$ its first marginal.
At finite depth the joint transformation retaining the marks preserves
$\pi\otimes\gamma$, since for each fixed mark sequence all three
factors in \eqref{eq:hol} preserve $\pi$. The marked transformation
is translation equivariant with finite propagation. Taking the weak
limit and then projecting gives
\[
 h(\mu_t)\le h(\rho_t)\le h(\mu).
\]
The entropy in the middle uses the marked reference.
By \eqref{eq:conjugate}, invariance of $\mu$ and shift invariance of
the marks, $F_*\mu_t=\mu_{t/\lambda}$. Hence
$h(\mu_t)=h(\mu_{t/\lambda})$. Iteration and lower semicontinuity at
$t=0$ force equality throughout.

For a block of length $l$, the joint relative entropy is its output
relative entropy plus the mutual information $I_l$ of its marks
and output. Thus $I_l/l\to0$. For $k$ disjoint consecutive blocks of
length $l$, independence of their marks gives $I_{kl}\ge kI_l$.
In detail, condition successively on the previous mark blocks in the
chain rule for mutual information with the full output. Independence
allows each previous block to be included with the output, which
can then be projected to the matching output block. Each term is at
least $I_l$. Hence $I_l=0$ for every $l$. Taking increasing blocks
gives independence of the entire output and marks.

It follows that $S(ta)_*\mu=\mu_t$ for $\gamma$-almost every $a$.
For a countable determining family of bounded continuous cylinder
tests the expectations depend continuously on $a$. The mark law has
full support on the product box, so equality holds everywhere in
the box. At $a=0$ it identifies $\mu_t=\mu$. Varying $t$ gives the
claim for all bounded sequences. Apply the identical entropy argument
to the second relation of \eqref{eq:conjugate} with $F^{-1}$.
\end{proof}

\subsection{Isolation of a single gate}
Fix a site $i_0$ and write $y$ for the selected $K$ control there at
time zero. At time $n\in\Z$ it acts at $i_0+cn$ with gate time
$f_n(y)=f(M^ny)$. For fixed controls let $D_n$ transport port
coordinates from the time-zero input to just before this gate,
using inverse steps when needed. Put
\begin{equation}\label{eq:Vn}
 V_n(u)=D_n^{-1}\Phi_{i_0+cn,\alpha}(u)D_n,\qquad
 \sup_z\|V_n(u)z-z\|_\infty\le C L^{|n|}|u|.
\end{equation}
The estimate follows from the bounded vector field and the return
Lipschitz bound, allowing a fixed partial step.

These conjugated flows commute and are independent of $y$. To verify
this in a finite window, compare two gate times $n<h$. Pull a local
operation at $h$ back to just before the gate at $n$ by conjugating
successively through the intervening layers. A site layer can involve
all ports at each already involved site, and a streaming layer enlarges
the set of sites by at most one on either side. This bounds both the
coordinates changed and the inputs used by the conjugated operation.
At time $n$ its support is within $h-n$ of $i_0+ch$, disjoint from
$i_0+cn$. Thus it commutes with the earlier gate. The forward argument
is the same. Altering any other use of $y$ in $D_n$ therefore has no
effect on $V_n$. For negative $n$ the inverse passage through the gate
itself commutes with its own flow. This proves both assertions.

For a translation supported at $i_0$ write $S(s),U_\infty(u)$ with
scalar arguments. Cancelling gates in \eqref{eq:hol}, the port parts
at depth $k$ are respectively
\begin{align*}
 &\prod_{0\le n<k} V_n\big(f_n(y)-f_n(y+s e_-)\big),\\
 &\prod_{-k\le n<0} V_n\big(f_n(y+u e_+)-f_n(y)\big).
\end{align*}
Indeed, replacing a single gate time by another inserts the flow
of their difference transported back to time zero. The commutations
just proved allow these replacements in any order. The first product
compares a forward orbit with a modified return. The second compares an
inverse orbit with a modified forward return.

Let $\Delta_s^-g(y)=g(y+s e_-)-g(y)$ and define $\Delta_u^+$ using
$u e_+$ in place of $s e_-$. Apply the four maps in the order
\[
 S(s),\qquad U_\infty(u),\qquad S(-s),\qquad U_\infty(-u).
\]
The control returns to $y$. At $n\ge0$ the two contributions
are $-\Delta_s^- f_n(y)$ and $\Delta_s^- f_n(y+u e_+)$.
At $n<0$ they are $\Delta_u^+f_n(y+s e_-)$ and
$-\Delta_u^+ f_n(y)$. Both give the same mixed difference.
If $B$ is the resulting operation, executing $S(s),B,S(-s),B^{-1}$
adds one further $\Delta_s^-$. Thus for each integer $d\ge1$ the
following operation fixes the controls and preserves $\mu$.
\begin{equation}\label{eq:diff}
             \prod_{n\in\Z} V_n\big((\Delta_s^-)^d\Delta_u^+ f_n(y)\big).
\end{equation}
For each fixed $d$ the composition identity holds at common finite
depth, with the product restricted to $-k\le n<k$. The uniform
approximation of each translation on a bounded parameter box and
continuity give convergence of the finite composition as $k\to\infty$.
Invariance of the limiting composition follows from
Lemma~\ref{lem:invhol}.

Set $s=1/2$. The numbers $\lambda^n+\lambda^{-n}$ are even integers
by the recursion with initial values $2,2m$ and trace $2m$.
On the exponential defining $f_n$, the multiplier of $\Delta_s^-$
is $-2$ at $n=0$ and otherwise satisfies
\[
       |e^{\pi\mathrm i\lambda^{-n}}-1|
                      \le\pi\lambda^{-|n|}.
\]
For $n<0$ this uses the even integer identity.
With $u=t(-2)^{-d}$ the gate time at zero in \eqref{eq:diff}
converges to $t\partial_1 f(y)$. The total remaining displacement
is bounded by
\[
 C\sum_{n\ge1}L^n(\pi\lambda^{-n})^d
 =C\,\frac{L(\pi/\lambda)^d}{1-L/\lambda^d}\longrightarrow0 .
\]
Here the other difference multiplier has modulus at most two, and
the zero gate can be put first by commutation, allowing the bound
\eqref{eq:Vn} to be summed. This proves invariance under
$V_0(t\partial_1 f(y))$ by testing bounded continuous cylinders.

Disintegrate $\mu$ over all controls. The last operation fixes these
controls. Using countably many rational $t$ and then continuity gives
invariance of the conditional port law $\mu_\omega$ under the whole
flow $V_0$, since $\partial_1 f(y)\ne0$ almost surely. Intersect the
full-measure sets for all sites and gates. At time zero $D_0$ consists
only of earlier gates at the same site, up to irrelevant disjoint
gates. Induction in the gate order removes these conjugations. We
have proved invariance of $\mu_\omega$ under every single-site flow
in \eqref{eq:gates} for every real time.

\subsection{From gate invariance to the Gibbs mixture}

We finish the proof of Proposition~\ref{prop:class}. Finite blocks have
finite relative entropy by \eqref{eq:spec}. In particular the coordinate
axes have zero mass, also conditionally for almost every $\omega$.
This uses the block marginal before conditioning and does not assume
absolute continuity given infinitely many controls.

Write $z_a=\sqrt{I_a}e^{-\mathrm i\vartheta_a}$ in a finite block.
The first flows in \eqref{eq:gates} translate $\vartheta_a$ at the
strictly positive speed $e^{-I_a}$. Disintegrating over the actions
and using rational times shows that the angles are independent uniform
variables given the actions. For an exchange edge $(a,d)$ let
$B(I)=e^{-I_a-I_d}\sqrt{I_a I_d}$,
$D=\partial_{I_a}-\partial_{I_d}$. Its Hamiltonian is
$B\cos(\vartheta_a-\vartheta_d)$. Differentiate the invariance identity
on the test $\varphi(I)\sin(\vartheta_a-\vartheta_d)$, where
$\varphi$ is smooth and compactly supported in the open positive
orthant. Angle averaging gives
\begin{equation}\label{eq:action}
 0=\tfrac12\int\big[B D\varphi+\varphi D B\big]\dd\mu_\omega^I
   =\tfrac12\int D(B\varphi)\dd\mu_\omega^I .
\end{equation}
The two factors $1/2$ come from the averages of squared sine and
cosine. The computation allows arbitrary extra test factors on
untouched sites. Since $B>0$ in the interior, the distributional
derivative of the action measure in each edge direction vanishes.

For a connected finite graph these directions span the tangent space
to the hyperplane of fixed total action. In coordinates consisting
of this total and linear coordinates along the hyperplane, take
product tests on open rectangles with closures in the domain.
Disintegration over the total gives zero distributional derivatives
in every tangent direction on almost every slice, simultaneously by
a countable rectangle basis and dense test families. Convolution on
smaller rectangles then gives constant densities there, and taking
the convolution scale to zero gives a constant multiple of Lebesgue
measure locally. The open simplex is connected, so the constants agree
throughout the slice. Its boundary has zero mass. The same argument
with several totals applies separately to the connected components.

First apply this to the stars within each site of a finite interval.
Conditional on the site totals the port law there is a product of
uniform complex sphere laws. Conditioning independent circular Gaussians
on their total squared norm gives precisely the uniform angles and
uniform squared moduli on the simplex obtained above. In particular every specified sitewise
unitary transformation and every within-site permutation preserves
$\mu_\omega$. Simultaneous site operations are legitimate on cylinders
because only finitely many act on a given test.

Let $\mathcal P$ denote streaming. Since $\mathcal B$ is invertible,
stationarity and invariance under the site operations now imply
$\mu_{\mathcal B\omega}=\mathcal P_*\mu_\omega$ almost surely.
Pull the exchange invariances at $\mathcal B\omega$ back through
$\mathcal P$. Within a receiving site any pair can be chosen by
conjugating a star edge by a permutation. One port can be chosen
from the group that stayed and one from a neighboring site. Hence
the resulting graph connects all ports of any finite interval using
only internal edges. Equation~\eqref{eq:action} on this connected
graph gives the uniform simplex law for the full interval conditional
on its total, again with independent uniform angles.

For an interval of $l$ sites put $m'=ql$ and let $A_l$ be its total
action divided by $m'$. Conditional on the controls the expectation
of each action is the same, by the interval symmetry just proved.
This expectation is finite almost surely. Indeed, taking $0<\beta<1/T_*$,
the one-site entropy inequality gives
\[
 \beta\E_\mu x_0\le
 \Dkl(\mu_{\{0\}}\Vert\pi_{\{0\}})+\log\E_\pi e^{\beta x_0}<\infty .
\]
Thus the conditional laws of $A_l$ on intervals exhausting the line
are tight. Given $A_l=u$, the first $k$ specified actions have the
law of
\[
       u\,\frac{(E_1,\ldots,E_k)}
                  {(E_1+\cdots+E_{m'})/m'},
\]
where the $E_j$ are independent unit exponentials, by the change
of variables to their sum and proportions. For each fixed $k$ this
converges to $u(E_1,\ldots,E_k)$ by the law of large numbers,
uniformly for $u$ in bounded sets against bounded Lipschitz tests.
Taking a weak limit of the conditional laws of $A_l$ gives a mixture
of $\Gamma_u$ on all finite blocks. A mass at zero would charge the
axes. The mixing law is unique, since the spatial mean per port
converges to $u$ under $\Gamma_u$.

Finally the mixing law is a measurable function of $\omega$, for
example by taking the conditional distribution of that spatial mean.
Translation covariance of the conditional probabilities makes this
function shift invariant. The product control law is ergodic under
shifts (separated cylinder events are independent), so the mixing
law is constant almost surely. This proves Proposition~\ref{prop:class}.
\hfill$\square$

\section{Space--time thermalization on the line}\label{sec:thermal}

\begin{proposition}\label{prop:replace}
For the mixing system let $C$ be a continuous cylinder function of
the current controls and ports with
$|C|\le C_0(1+\sum_{j\in\Lambda}x_j^2)$ for a fixed finite set
$\Lambda$. Let $w$ be bounded with compact support in
$[0,\infty)\times\R$ and with discontinuity set of Lebesgue measure
zero. Then
\begin{equation}\label{eq:replace}
 \frac1{N^3}\sum_{n,i} w(n/N^2,i/N)\,
 C\big(\tau^{-i}F^n(\omega,z)\big)
 \ \longrightarrow\
 \int w(s,X)\,\E_{\pi_{T_s(X)}}C\dd X\dd s
\end{equation}
in $L^1$.
\end{proposition}
\begin{proof}
Choose a fixed rectangle of positive area containing the support.
Normalize counting measure on its space--time grid to mass one.
At each grid point record $(s,X)=(n/N^2,i/N)$ and the configuration
$\tau^{-i}F^n(\omega,z)$. Denote the random empirical probability by
$\mathfrak m_N$ and its expectation by $\overline{\mathfrak m}_N$.
The first marginal converges to normalized Lebesgue measure $\rho$.
By \eqref{eq:xbound} each port coordinate is tight, and controls live
in compact sets. Choosing coordinate compacts with a summable sequence
of tail probabilities gives tightness on the countable product.

Take a weak limit $\rho(\dd s,\dd X)\mu_{s,X}$ of expected measures.
For a bounded continuous cylinder test times a continuous function
of $(s,X)$, shifting the root by one site or advancing by one step
costs only a boundary fraction and the modulus of continuity of the
macroscopic weight. Consequently $\mu_{s,X}$ is invariant under both
$\tau$ and $F$ for almost every $(s,X)$, using a countable determining
family. Its control marginal is $\pi_\omega$, since this is true
at each individual grid point.

\paragraph{Entropy at the sampled root.}
Take $T_*$ equal to the outside temperature. The initial relative
entropy on the whole line with respect to $\pi$ is
\[
 q\sum_i\big[T_0(i/N)/T_*-1-\log(T_0(i/N)/T_*)\big]\le C N .
\]
The same bound holds after any number of steps by preservation of
$\pi$. For each fixed length $l$ and time, partition the possible
block starts into $l$ residue classes. Within each class the blocks
are disjoint, so the sum of their marginal entropies is at most
$CN$. Summing over classes and dividing by the number of sites
in the rectangle bounds the mean block entropy by $C_{\rm rect}l$,
uniformly in time. This estimate concerns a sampled root. It gives
no uniform entropy bound for an arbitrarily chosen microscopic site.

More explicitly, project $\overline{\mathfrak m}_N$ to the macroscopic
coordinates and the block $[1,l]$. Its entropy relative to its grid
marginal times $\pi_{[1,l]}$ is exactly that mean block entropy.
Both measures converge along the subsequence. Joint lower
semicontinuity, from the same variational formula as in \eqref{eq:spec},
and disintegration give
\[
 \int \Dkl((\mu_{s,X})_{[1,l]}\Vert\pi_{[1,l]})\dd\rho
 \le C_{\rm rect}l .
\]
Divide by $l$ and apply Fatou to the limit in \eqref{eq:spec}. Thus
$h(\mu_{s,X})<\infty$ almost everywhere, and Proposition~\ref{prop:class}
applies.

\paragraph{Identification of temperature.}
By \eqref{eq:densitybound}, for a block average of $l$ consecutive
site energies the mean square deviation from its deterministic mean
is at most $C/l$. For fixed $l$ this mean tends uniformly on the
rectangle to $qT_s(X)$ by \eqref{eq:approx}. Pass to the limit by
nonnegative truncation. If $\nu_{s,X}$ is the mixture of
Proposition~\ref{prop:class}, Jensen's inequality within each component
gives
\[
 \int\!\int q^2(u-T_s(X))^2\,\nu_{s,X}(\dd u)\dd\rho
 \le\int\E_{\mu_{s,X}}\left|
       l^{-1}\sum_{j=1}^l x_j-qT_s(X)\right|^2\dd\rho\le C/l .
\]
Letting $l$ increase identifies the single component $\pi_{T_s(X)}$
and hence the limit of every expected subsequence.

\paragraph{Concentration of the averages.}
For a bounded continuous test, if the empirical integral failed to
converge in probability to its limiting mean, a subsequence would
have deviations of one fixed sign and size with probability at least
$\gamma>0$. Take the expectations of $\mathfrak m_N$ conditional
on those events. They are dominated by $\gamma^{-1}\overline{\mathfrak m}_N$,
so they are tight and any limit has the same macroscopic marginal
$\rho$. Spatial invariance of its conditional laws still follows by
the deterministic boundary estimate. Almost everywhere they are
dominated by $\gamma^{-1}\pi_{T_s(X)}$. The density of an invariant
law with respect to this shift-ergodic product is shift invariant,
hence constant. The conditional limit is therefore the original
one, contradicting the signed deviation.

Bounded convergence in probability now gives $L^1$ convergence.
For bounded weights continuous almost everywhere the same passage
holds by approximation on the macroscopic grid, whose limiting
marginal gives the discontinuities zero mass. For unbounded $C$,
\eqref{eq:xbound} bounds its $p/2$ moment uniformly with $p/2>1$.
Truncation therefore costs $o(1)$ uniformly as the cutoff increases.
Restoring the rectangle area proves \eqref{eq:replace}.
\end{proof}

\section{Density fluctuations and the variance difference}

\subsection{Backward weights and their tails}\label{sec:weights}
Fix times $t_j\in[0,S]$ and tests $\phi_j$, $1\le j\le m_0$.
Scalar coefficients may be absorbed into the tests. Write
$k_j=\lfloor N^2t_j\rfloor$, $\phi_{j,N}(i)=\phi_j(i/N)$ and put
\begin{align*}
 A^N&=\sum_j P^{k_j}\phi_{j,N},&
 A(X)&=\sum_j H_{t_j}\phi_j(X),\\
 B_n^N&=\sum_{j:n<k_j}P^{k_j-1-n}\phi_{j,N},&
 D(s,X)&=\sum_{j:s<t_j}\partial_X H_{t_j-s}\phi_j(X).
\end{align*}
Using the centered \eqref{eq:back} we obtain
\begin{align}
 \sum_j Y_{t_j}^N(\phi_j)
 &= Z_0^N+Z_1^N,\qquad
 Z_0^N=N^{-1/2}\sum_i A_i^N(x_i^0-m_i^0),\notag\\
 Z_1^N&=\sum_{n,i}\eta_i^n(h_{n,i}^N),\qquad
 h_{n,i}^N(v)=N^{-1/2}B_n^N(i+v).                         \label{eq:decomp}
\end{align}
Every sum has finite support for fixed $N$. Orthogonality gives
$\E Z_0^N Z_1^N=0$. In both descriptions the variance of $Z_1^N$
is the sum of the expectations of the corresponding one-event
variances. For permutation this statement uses the transferred
second moments.

We give the approximation explicitly to control both the end of
each time interval and the infinite spatial domain. The weight
$A_i^N$ converges uniformly to $A(i/N)$ by \eqref{eq:approx}.
Subtract $N^{-1/2}B_n^N(i)$ from $h_{n,i}^N$, which changes neither
$\eta$ nor $\cV$. The resulting weights are uniformly $O(N^{-3/2})$.
Up to an error vanishing in the squared-weight sum, they equal
\begin{equation}\label{eq:linweight}
         \widetilde h_{n,i}^N(v)=N^{-3/2}D(n/N^2,i/N)v
\end{equation}
on any fixed compact spatial window. Indeed the first normalized
difference estimate following \eqref{eq:approx} gives error
$O(N^{-5/2})$ per weight, using the bounded time derivative of
$\partial_XH_u\phi_j$ down to $u=0$. The indicators $n<k_j$ and
$n/N^2<t_j$ can differ on at most one time layer per $j$, where
the coarser $O(N^{-3/2})$ error suffices.

For the tail, let $f_N$ be a sampled test or one of its normalized
first differences, supported on $|i|\le R_0 N$ with bounded supremum.
For $R>R_0+1$, Jensen and symmetry of the walk give
\begin{align}
 \frac1N\sum_{|i|>RN}|(P^l f_N)_i|^2
 &\le \frac1N\sum_j|f_N(j)|^2
       \prob(|j+S_l|>RN)
 \le \frac{C_S}{(R-R_0)^2},\qquad l\le SN^2,             \label{eq:tail}
\end{align}
where $S_l$ is the displacement of a walk with transition $P$ and
$\E S_l^2=2l/3$. Commuting differences through $P$ gives the same
bound for the sum of $\cV(h_{n,i}^N)$ outside the window over all
$n$, since the remaining factor per layer is $N^{-2}$. The continuous
version follows from the same argument with the Gaussian kernel.
Thus truncation at $R$, followed by \eqref{eq:linweight} inside the
window, has vanishing $L^2$ cost for the noise as $N\to\infty$ and
then $R\to\infty$, by \eqref{eq:noisebound}. This order of limits
keeps the number of events per moving label under control.

The initial variance tends to
\begin{equation}\label{eq:initvar}
 \Var Z_0^N=\frac qN\sum_i (A_i^N)^2 T_0(i/N)^2
       \ \longrightarrow\ q\int T_0^2 A^2\dd X .
\end{equation}
The maximal coefficient is $O(N^{-1/2})$, the coefficient square
sum is bounded, and the initial centered third absolute moments are
uniformly bounded. Thus the independent initial sum has the Gaussian
limit with variance \eqref{eq:initvar}, for example by
Lemma~\ref{lem:clt}.

\subsection{Conditional variance in the mixing system}
At fixed $R$ use \eqref{eq:linweight} on $|i|\le RN$, zero outside.
The sum of the predictable variances in the label order is exactly
\begin{equation}\label{eq:quadratic}
 N^{-3}\sum_{n,\,|i|\le RN}
       D(n/N^2,i/N)^2 W_i^{\mix,n}(\iota).
\end{equation}
Here $W^{\mix}(\iota)$ is a continuous local function of the incoming
ports and $K$ controls, bounded by $C x^2$. Proposition~\ref{prop:replace}
and \eqref{eq:eqw} give $L^1$ convergence of \eqref{eq:quadratic} to
\[
          v_R=2b\int_0^S\int_{|X|\le R}T_s^2D(s,X)^2\dd X\dd s .
\]
The weights have only finitely many time discontinuities. A label
line crosses this spatial window in at most $C_R N$ steps, and at most
$C_{R,S}N^2$ labels occur. The conditional moment estimate in the
proof of Lemma~\ref{lem:bounds}, followed by \eqref{eq:xbound}, gives
\[
 \|G_\ell\|_p^2\le C\sum_{i-cn=\ell}\cV(\widetilde h_{n,i}^N)
        \one_{\{|i|\le RN\}}\le C_R N^{-2},\qquad
 \sum_\ell\E|G_\ell|^p\le C_{R,S}N^{2-p}\to0 .
\]
In Lemma~\ref{lem:clt} take $B=\exp(\mathrm i Z_0^N)$, known before
any star label is exposed. The limiting characteristic function
factors into that of the initial term and the centered Gaussian
characteristic function with variance $v_R$. Removing $R$ by
\eqref{eq:tail} proves \eqref{eq:gauss} for all finite linear
combinations, with independence of the two white noises. Convergence
of second moments follows from \eqref{eq:quadratic} in $L^1$ and the
same tail estimate. In particular
\begin{equation}\label{eq:mixvar}
 \Var Y_t(\phi)= q\int T_0^2(H_t\phi)^2\dd X+
 2b\int_0^t\int T_s^2|\partial_X H_{t-s}\phi|^2\dd X\dd s .
\end{equation}

\subsection{Permutation variance during relaxation}
For a single test we use the following expansion in \eqref{eq:wp}.
\[
 \sum_a(I_a-\bar I)^2
 =\left(1-\frac1q\right)\sum_a I_a^2
       -\frac1q\sum_{a\ne d} I_a I_d .
\]
Consequently \eqref{eq:inputs} gives, with $s=n/N^2$ and $X=i/N$,
\begin{equation}\label{eq:pwlim}
 \E W_i^{\perm,n}(h)
  =q\cV(h)\big[2H_s(T_0^2)(X)-T_s(X)^2+o(1)\big].
\end{equation}
The error in brackets is uniform on compact windows and independent
of $h$. The calculation may be done throughout in the auxiliary
system, since the variance in \eqref{eq:decomp} transfers exactly.
As $\cV(\iota)=2/3$, inserting \eqref{eq:linweight} into
\eqref{eq:pwlim} and using \eqref{eq:tail} gives
\begin{align}
 \lim_N\Var_{\perm}Y_t^N(\phi)
 &=q\int T_0^2(H_t\phi)^2\dd X\notag\\
 &\quad+2b\int_0^t\int
       [2H_s(T_0^2)-T_s^2]|\partial_X H_{t-s}\phi|^2\dd X\dd s .
                                                        \label{eq:permvar}
\end{align}
Subtracting \eqref{eq:mixvar} gives \eqref{eq:gap}. For every $s>0$
the bracket in \eqref{eq:gap} is the variance of $T_0$ under a
strictly positive heat kernel. It is positive at every $X$ for a
nonconstant profile. The derivative of $H_{t-s}\phi$ cannot vanish
identically for $\phi\ne0$, since an $L^2$ constant would be zero and
the Fourier multiplier of $H_{t-s}$ is strictly positive. This proves
strictness. The fourth moment bound in \eqref{eq:densitybound}
implies tightness and uniform integrability of the squares of the
permutation readings. Every weak subsequential limit thus has variance
\eqref{eq:permvar}. No fourth-moment convergence is needed.

\subsection{Equilibrium Gaussian limit for the permutation system}
At constant temperature, conditional on all labels a linear combination
of density readings is a sum of independent centered initial exponentials
with deterministic coefficients. For $u\le t$ let $X_{i,a}(l)$ be
the site reached from $(i,a)$ at layer $k_u$ after $l=k_t-k_u$ steps.
The conditional covariance between $Y_u^N(\phi)$ and $Y_t^N(\psi)$ is
\begin{equation}\label{eq:condcov}
       \frac{T^2}{N}\sum_{i,a}\phi(i/N)\psi(X_{i,a}(l)/N) .
\end{equation}
Bijection of the slots up to the earlier time is what permits this
formula even when the earlier layer itself depends on all the labels
used so far.

For $t>u$ a single walk gives the limit
$qT^2\int\phi H_{t-u}\psi\dd X$ in expectation. In the square of
\eqref{eq:condcov}, identical slots cost $O(N^{-1})$. For distinct
slots Lemma~\ref{lem:two} makes the covariance of their bounded
endpoint tests tend to zero uniformly over the compact set of scaled
starting positions. Otherwise an offending subsequence would have
convergent scaled starts, contradicting the lemma. Thus the conditional
covariance converges in $L^2$ to its deterministic limit. For equal
times the Riemann sum is deterministic from the outset.

For any fixed linear combination the maximum coefficient on an initial
energy is $O(N^{-1/2})$ and the squared coefficient sum is bounded
uniformly in the labels, by bijectivity for each test. Expansion of
the independent conditional characteristic functions through second
order has total third-order error $O(N^{-1/2})$. Averaging yields the
claimed Gaussian limit. The mixing limit at constant temperature has
the same covariance by the exact finite-scale agreement and second
moment convergence. This completes the proof of
Theorem~\ref{th:main}. \hfill$\square$

\subsection{Integrated current tests}
For completeness, the density limit identifies the joint limit with
the smooth current tests in \eqref{eq:J} on the mixing side, and at
equilibrium on both sides. Its current component is
\begin{align}
 J_t(\psi)
 &=\frac{\sqrt q}{3}\,\cW_0\left(T_0\int_0^t H_s\psi'\dd s\right)
   +\sqrt{2b}\int_0^t\int_{\R}
              T_s(X)(H_{t-s}\psi)(X)\,W(\dd s,\dd X).
                                                        \label{eq:Jl}
\end{align}
Indeed for $\psi=\Phi'$ with compactly supported smooth $\Phi$,
the conservation law \eqref{eq:conservation} gives exactly
$Y_t^N(\Phi)-Y_0^N(\Phi)=J_t^N(\nabla_N^+\Phi)$, using the array
$\nabla_N^+\Phi_i=N(\Phi_{i+1}-\Phi_i)$. For any finitely supported array $a$, the
estimates following \eqref{eq:approx} give, with
$\|a\|_{2,N}^2=N^{-1}\sum_i a_i^2$,
\[
 \|J_t^N(a)\|_2
 \le C\big(\sqrt t\,\|a\|_{2,N}+t\,\|\nabla_N^+a\|_{2,N}\big).
\]
Thus the discrete derivative can be replaced by the sampled $\psi$.
Formula \eqref{eq:gauss} then gives \eqref{eq:Jl}, since
$H_t\Phi-\Phi=\frac13\int_0^t H_s\psi'\dd s$.
For general $\psi$ subtract
$(\int\psi)\,R^{-1}\zeta(\cdot/R)$ with $\zeta\in C_c^\infty$
of integral one. The difference has a compactly supported primitive.
The subtracted term costs $O_t(R^{-1/2}+R^{-3/2})$ in the limiting
upper bound above, and likewise in \eqref{eq:Jl} by the white-noise
isometry and heat contraction. Let $R\to\infty$. This excludes an
undetected spatially constant current component on the line.

\section{Scope of the comparison}
The conductivity obtained by summing equilibrium current correlations
agrees with the coefficient of the macroscopic temperature gradient
in both systems. The conditional variance during relaxation samples
more information. In the permutation system the original port energies
survive intact, and the heat kernel averages the initial squared
temperature before the second moment is formed. In the mixing system
the squared temperature of the local Gibbs state enters the variance.
Their difference in \eqref{eq:gap} is visible using the total energy
alone. The permutation dynamics carries additional conserved
quantities, for example the sum of squared port energies in finite
volume. Thus the example leaves open what equilibrium data suffice
within a class constrained to have only one conserved field.

\section*{Author contributions and AI disclosure}
Zhonghan Wang conceived and led the research, defined the objectives and verification standards, and takes full responsibility for the manuscript. AI assistance (OpenAI Codex) was used for mathematical derivation, literature checking, numerical and symbolic calculations, drafting, and internal verification. Independent cross-model verification and prior-art checking were conducted using Google Gemini.

\end{document}